\documentclass{amsart}

\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Least-area cycles modulo two in flat four-tori},
  pdfauthor={Kachon Ng},
  pdfsubject={Systolic geometry and the geometry of numbers},
  pdfkeywords={flat torus, mod 2 systole, rectifiable cycle, Rankin invariant}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathbf M}
\newcommand{\HH}{\mathcal H}
\newcommand{\HS}{\mathrm{HS}}
\DeclareMathOperator{\sys}{sys}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\vol}{vol}

\begin{document}

\title[Least-area cycles modulo two in flat four-tori]{Least-area
cycles modulo two\\ in flat four-tori}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}

\begin{abstract}
On every flat four-torus the least area of a homologically nonzero
rectifiable two-cycle modulo two equals the least covolume \(\Delta\)
of a rank-two sublattice of the period lattice. The minimizers are
precisely the translates of two-dimensional subtori of area \(\Delta\).
This gives the sharp constant one in dimension four for a systolic
bound proposed by Hastings. In each nonzero class admitting a cycle
of area at most \(2\Delta/\sqrt3\), all minimizers are translates of
a single subtorus. For every such cycle we bound the mean squared
deviation of its tangent planes from the plane of that subtorus.
The proof uses circle sections to bound shortest periods in several
congruence classes simultaneously. For period lattices in
\(\mathbb Z^4\), we also prove the sharp lower bound \(\Delta\) for
the cubical systole and characterize equality.
\end{abstract}

\maketitle

\section{Introduction}

On a flat four-torus, every two-cycle of least area among all nonzero
homology classes modulo two is a translate of a two-dimensional
subtorus. The competitors may be singular or nonorientable.

Let \(\Lambda\) be a full lattice in Euclidean \(\R^4\), let
\(T=\R^4/\Lambda\), and put
\[
 V=\covol\Lambda,\qquad
 \Delta=\Delta_2(\Lambda)
   =\min_{\substack{u,v\in\Lambda\\u\wedge v\ne0}}|u\wedge v|.
\]
Here \(|u\wedge v|\) is the area of the parallelogram spanned by
\(u,v\). A two-plane \(P\) is \emph{rational} if \(\Lambda\cap P\)
has rank two. Write \(T_P=P/(\Lambda\cap P)\subset T\).
The minimum exists by discreteness of \(\bigwedge^2\Lambda\).
A minimizing pair generates the full lattice in its plane, since
saturation divides area by the index. Thus \(\Delta\) is the least
area of a subtorus \(T_P\). Each \(T_P\) is homologically nonzero
modulo two, as a basis of \(\Lambda\cap P\) extends to one of
\(\Lambda\).

We work with rectifiable cycles over \(\F\) and identify a closed
surface with its fundamental cycle. Write \(\M\) for mass and
\(\sys_2(T;\F)\) for the infimum of \(\M(Z)\) over two-cycles \(Z\)
with \([Z]\ne0\) in \(H_2(T;\F)\).

\begin{theorem}\label{thm:main}
For every flat four-torus \(T=\R^4/\Lambda\),
\[
                   \sys_2(T;\F)=\Delta_2(\Lambda).
\]
A rectifiable two-cycle of nonzero class realizes this minimum
if and only if it is a translate of \(T_P\) for some rational plane
\(P\) with \(\vol_2(T_P)=\Delta_2(\Lambda)\).
\end{theorem}

The unit four-torus has six coordinate two-tori of area one.
The next theorem gives uniqueness of the direction within a class
and controls the tangent planes of a competitor. Identify tangent
spaces by translation and write \(\Pi_E\) for orthogonal projection
onto \(E\). For a cycle \(Z\), let \(\|Z\|\) be its mass measure and
\(\Pi_x\) the projection onto its approximate tangent plane at \(x\).

\begin{theorem}\label{thm:near}
Suppose \(0\ne w\in H_2(T;\F)\) has a representative of mass at most
\(2\Delta/\sqrt3\). There is a unique rational two-plane \(P\)
such that the least-mass cycles in \(w\) are precisely the translates
of \(T_P\). Every representative \(Z\) of \(w\) with mass
\({A\le 2\Delta/\sqrt3}\) satisfies
\begin{equation}\label{eq:tilt}
 \frac{1}{A}\int_T\|\Pi_x-\Pi_P\|_{\HS}^2\,d\|Z\|(x)
 \le 12\left(1-\frac{\Delta^2}{A^2}\right),
\end{equation}
where \(\|\cdot\|_{\HS}\) is the Hilbert--Schmidt norm.
\end{theorem}

The deficit in \eqref{eq:tilt} is measured from the global minimum
\(\Delta\). On \(\R^4/D_4\), for example, the coordinate two-tori
minimize in their classes at the upper endpoint
\({2\Delta/\sqrt3=2}\) (Example~\ref{ex:Dfour}). We do not know
the optimal cutoff in Theorem~\ref{thm:near}.

Uniqueness can fail at larger areas even for a class represented by a
subtorus. In the standard unit torus, the planes spanned by
\(e_1+e_2,e_3\) and \(e_1-e_2,e_3\) give the same class modulo two.
Both tori have area \(\sqrt2\), and both minimize in their class.
Indeed, under each of the coordinate projections to the \(13\)- and
\(23\)-tori, every representative pushes forward to the fundamental
cycle modulo two by the degree argument in
Section~\ref{sec:homology}. The integral of each absolute Jacobian is therefore
at least one. On any two-plane the sum of these two Jacobians is at
most \(\sqrt2\) by Cauchy--Schwarz, since they are the absolute
values of two components of a unit simple bivector. This proves the
lower bound \(\sqrt2\). Other classes, such as the sum of the
\(12\)- and \(34\)-coordinate tori, admit no subtorus representative
at all. The obstruction is the rank of the alternating form described
in Section~\ref{sec:sections}.

\subsection*{The question of Hastings}
For a full lattice in \(\R^{2q}\), let \(\Delta_q\) be the least
covolume of a rank-\(q\) sublattice. Hastings \cite{HastingsMO}
asked whether the \(q\)-systole modulo two is at least
\(c^q\Delta_q\) for some absolute \(c>0\). His published
formulations \cite[Conjectures~1 and~2]{Hastings} concern, respectively,
unit cubical cycles for \(\Lambda\subseteq\Z^{2q}\) and smooth cycles
for arbitrary period lattices. Ng \cite[Theorem~A]{Ng} compares the
two infima obtained by dividing each systole by \(\Delta_q\) and
varying the lattice, with a factor of at most \(2^q\).

In dimension four Theorem~\ref{thm:main} gives the geometric minimum
for each lattice. The same value holds for smooth singular cycles
with parametric area (see also \cite[Remark~2.1]{Ng}). Passing to
the associated rectifiable chain preserves the class and can only
decrease area. Conversely, a shortest subtorus admits a smooth
triangulation of the same area. A smooth singular minimizer thus
induces a fundamental cycle as in Theorem~\ref{thm:main}.
For cubical cycles we obtain
the sharp lower bound \(\Delta\), which can be strict for an individual
lattice (Section~\ref{sec:consequences}). Thus both normalized infima
of Ng equal one in dimension four. The uniform question in all
dimensions remains open to our knowledge.

\subsection*{Integral and unoriented cycles}
For oriented subtorus classes the lower bound follows by integrating
a parallel form \cite[Proposition~7.1]{Berger}. Lawson
\cite[Theorems~4.2 and~5.1]{Lawson} classified the least-mass integral
cycles in a decomposable class and computed the minimum in every
integral class of codimension two. For a nonsimple integral two-class on a
flat four-torus, the lower bound is \(2\sqrt V\)
\cite[\S2.E]{Gromov}. Indeed, in an orthonormal frame the class
has the form \(z=a e_1\wedge e_2+b e_3\wedge e_4\), with \(a,b>0\).
The integral top vector \(z\wedge z/2\) gives \(ab\ge V\), and a
parallel form of comass one gives mass at least \(a+b\).
Rankin's inequality \(\Delta^2\le 3V/2\) thus separates these
classes from the integral minimum.

Every homology class modulo two on a torus lifts to an integral
class, but a given cycle need not admit a consistent orientation.
The general comparison
\({\sys_2(M;\Z)\le\sys_2(M;\F)}\) in \cite[\S1.3.2]{Bog} can fail.
On the product of the unit round
spaces \(\mathbb{RP}^3\times S^2\), the integral two-systole is
\(4\pi\) by projection to \(S^2\), which induces an isomorphism on
integral \(H_2\). A projective plane of area \(2\pi\) in the first factor
represents a nonzero class modulo two.

In dimension three, Ros \cite[Theorem~2]{Ros}
announced that area minimizers in a prescribed nonzero class modulo
two on a flat torus are planar tori. In dimension four the
codimension is two, and even a sum of two coordinate tori can
give a class of rank four.

\subsection*{Idea of the proof}
Cut a piecewise smooth representative of \(w\ne0\) by
a circle-valued character. Almost every level has a total period
prescribed modulo \(2\Lambda\) by \(w\) and the character.
These residues form a space of dimension two or four, the image
of contraction by \(w\). Coarea bounds the shortest period in each
residue class by means of the average tangent projection. This
bound extends to rectifiable cycles (Lemma~\ref{lem:slice}).

In rank four we combine three bounds using the area of a triangle
and apply Rankin's theorem to the dual lattice. An analysis of
equality then gives the strict inequality \({A>2\Delta/\sqrt3}\)
for the mass \(A\).

In rank two we lift the class to a rational plane. We extend its
covectors to the dual lattice and average to cancel mixed terms.
When \(A\) is small, a first estimate rules out shorter periods
outside the plane in the relevant residue classes. A second compares
\(A\) with the area of the subtorus and controls the normal component
of the tangent planes. We prove Theorems~\ref{thm:main}
and~\ref{thm:near} in Sections~\ref{sec:minimum} and~\ref{sec:near},
respectively. Section~\ref{sec:trace} determines how much follows
from the quadratic inequalities alone.

\section{Sections by characters}\label{sec:sections}

Put \(L=\Lambda/2\Lambda\). The usual identifications for the torus are
\[
 H_1(T;\F)=L,\qquad H_2(T;\F)=\bigwedge\nolimits^2_{\F} L,\qquad
 H^1(T;\F)=L^*=\Lambda^*/2\Lambda^*.
\]
Here \(\Lambda^*\) denotes the dual lattice and a bar denotes
reduction modulo two. Each \(w\in H_2(T;\F)\) defines a contraction
\(C_w\colon L^*\to L\) by
\[
             k(C_w h)=(h\wedge k)(w).
\]
The alternating form on the right has even rank. For \(w\ne0\)
the possibilities are rank two, when \(w\) is decomposable, and
rank four, when \(C_w\) is an isomorphism. This follows by splitting
off a pair on which the form is nonzero and restricting to its
orthogonal complement over \(\F\).

For \(\alpha\in L\) define
\[
                 \ell(\alpha)=\min_{\bar v=\alpha,\ v\in\Lambda}|v|.
\]
Identify covectors with vectors via the metric \(g\) and write
\(Q[h]=\langle Qh,h\rangle\) for symmetric \(Q\). For a cycle
\(Z\) with \(w=[Z]\ne0\) set
\[
 \mu=\|Z\|,\qquad A=\mu(T),\qquad
 Q=\frac1A\int_T\Pi_x\,d\mu(x).
\]
In particular \(0\le Q\le I\) and \(\tr Q=2\).

\begin{lemma}\label{lem:slice}
For every \(h\in\Lambda^*\),
\begin{equation}\label{eq:slice}
  \ell(C_w\bar h)\le\int_T|\Pi_x h|\,d\mu(x)
                 \le A\sqrt{Q[h]}.
\end{equation}
\end{lemma}

On a smooth surface the first inequality follows by taking level
curves of the character \(f_h\colon T\to\R/\Z\),
\(f_h(x)=h(x)\bmod1\), and applying coarea. For rectifiable cycles
we first prove a weaker mass bound for every translation-invariant
Riemannian metric. Stretching the metric along \(h\) recovers
\eqref{eq:slice}.

\subsection{Approximation and homology}\label{sec:homology}
We use finite-mass rectifiable chains with rectifiable boundary over
the normed group \(\F\), \(|1|=1\), as in \cite{DP,DPH}.
In particular, \(\mu\) is \(\HH^2\) restricted to a countably
rectifiable Borel set. We use the area formula in charts
\cite[\S2.4]{DP} and the
boundary identity for pushforwards
\cite[Theorem~5.2.4(4)]{DPH}.

For any translation-invariant Riemannian metric on \(T\)
and any \(\epsilon>0\),
there is a closed triangulated surface \(\Sigma\) with Euclidean
triangles and a continuous map \(\phi\colon\Sigma\to T\), smooth on
each closed triangle, such that
\begin{equation}\label{eq:approx}
 \operatorname{area}(\Sigma)\le\M(Z)+\epsilon,\qquad
 \|D\phi\|\le1+\epsilon,\qquad
 \phi_\#\Sigma\sim Z.
\end{equation}
Here the differential bound holds face by face, \(\sim\) denotes
homology by a rectifiable filling, and \(\Sigma\) may be disconnected
or nonorientable.

Indeed, take a smooth isometric embedding
\(i\colon T\to\R^n\) by Nash's theorem \cite{Nash}. It preserves
tangential areas and is bi-Lipschitz onto its image by compactness.
For \(0<\delta<\epsilon\), De Pauw's theorem
\cite[Theorem~4.2(A),(C),(D)]{DP}
gives a polyhedral cycle \(B\) with \(\M(B)\le\M(Z)+\delta\)
and \(B-i_\# Z=\partial U\) for a rectifiable three-chain \(U\).
Both \(B\) and \(U\) are supported in the closed \(\delta\)-neighborhood
of \(i(T)\). The ambient space is finite dimensional, the support of
\(Z\) is compact and its zero boundary is polyhedral, as required in
part (D) of that theorem.

On a closed Euclidean subset with the induced distance, inclusion
is isometric on flat chains \cite[Theorem~5.2.3(1)]{DPH}. Thus the
boundary identity holds in the closed tube itself. For small enough
\(\delta\) the nearest-point retraction to \(i(T)\) is smooth on a
neighborhood of the tube and Lipschitz on it. Its differential has
norm at most \(1+\epsilon\), since along \(i(T)\) it is orthogonal
projection. Retracting \(U\) and applying \(i^{-1}\) gives the filling
in \(T\).

Triangulate \(B\) after cancellation, so the sum of the triangle
areas is \(\M(B)\). Each edge has even incidence. Pair the incident
triangles along every edge and split each vertex according to the
circular components of its link. After subdivision if necessary, this
gives \(\Sigma\), with \(\phi\) the retraction followed by \(i^{-1}\).
This proves \eqref{eq:approx}.

These representatives identify rectifiable homology in degree two
with singular homology. Each smooth singular simplex gives a
rectifiable chain by pushforward, compatibly with boundary
\cite[Theorem~5.1.1]{DPH}. Smooth singular chains compute
the usual homology here. Indeed, a continuous simplex straightens by
lifting to \(\R^4\), interpolating its vertices affinely and projecting
back. This respects faces since lifts differ by translations, and
the straight-line prism homotopy is smooth on smooth simplices.
The map to rectifiable homology is onto by \eqref{eq:approx}.
For injectivity, take the six pairs of characters in a basis of
\(\Lambda^*\). Under each pair, a smooth singular two-cycle pushes
forward to its degree modulo two times the fundamental chain of the
two-torus. Indeed, at almost every common regular value away from
the edge images, the parity of the preimage count computes both the
local degree and the multiplicity of the pushforward. Every
rectifiable three-chain pushes forward to zero in the two-torus
by the area formula. Hence homologous rectifiable two-cycles have
identical pushforwards, so the degree formula extends to all of
them by \eqref{eq:approx}. In particular a rectifiable boundary
has all six degrees zero. These degrees are exactly the six
coordinates in \(\bigwedge^2_{\F}L\).

\subsection{The period of a section}
\begin{proof}[Proof of Lemma~\ref{lem:slice}]
First we prove
\begin{equation}\label{eq:weak}
                    \ell(C_w\bar h)\le |h|\,\M(Z)
\end{equation}
for any translation-invariant Riemannian metric. Take \(\Sigma,\phi\) as in
\eqref{eq:approx}.
For almost every \(s\in\R/\Z\) the level
\(L_s=(f_h\circ\phi)^{-1}(s)\) consists of piecewise smooth
circles. By Sard's theorem we may take \(s\) regular on faces and
edges and avoid the vertex values. We claim that
\({(\phi|_{L_s})_*[L_s]=C_w\bar h}\) in \(H_1(T;\F)\).
Pair with any \(\bar k\in L^*\). The degree modulo two of
\((f_k\circ\phi)|_{L_s}\), summed over the circles, equals the
degree modulo two of \((f_h,f_k)\circ\phi\) on \(\Sigma\).
This follows by counting preimages of
\((s,t)\) with \(t\) regular on the level arcs and away from the
images of their endpoints. This degree is
\((\bar h\wedge\bar k)(w)\).

Orient the circles arbitrarily and lift their images to paths in
\(\R^4\). The sum of the displacements is a period reducing to
\(C_w\bar h\). Hence the total length of the images, counted with
multiplicity, is at least \(\ell(C_w\bar h)\). Integrate in \(s\) on
\(\R/\Z\) with total length one. Mapping the curves by \(\phi\)
increases lengths by a factor of at most \(1+\epsilon\), and on each
triangle the derivative of \(f_h\circ\phi\) has norm at most
\((1+\epsilon)|h|\). Coarea on the triangles gives
\[
  \ell(C_w\bar h)\le(1+\epsilon)^2|h|\operatorname{area}(\Sigma).
\]
Letting \(\epsilon\) tend to zero proves \eqref{eq:weak}.

Apply \eqref{eq:weak} to \(g_t=g+t\,h\otimes h\) for each \(t>0\).
The identity between the two metrics is bi-Lipschitz and preserves
the class. Period lengths can only increase, whereas the dual norm
of \(h\) becomes \(|h|/\sqrt{1+t|h|^2}\le t^{-1/2}\).
The determinant formula for a rank-one perturbation of the metric
on each approximate tangent plane gives
\[
 \ell(C_w\bar h)
 \le t^{-1/2}\M_{g_t}(Z)
 =\int_T\sqrt{t^{-1}+|\Pi_x h|^2}\,d\mu(x).
\]
The integrand differs from \(|\Pi_x h|\) by at most \(t^{-1/2}\).
Letting \(t\to\infty\) proves the first inequality of \eqref{eq:slice}.
The second is Cauchy--Schwarz.
\end{proof}

\begin{lemma}\label{lem:rigid}
Suppose \(P\) is a rational two-plane, \(\Pi_x=\Pi_P\) for
\(\mu\)-almost every \(x\), and \(A=\vol_2(T_P)\). Then \(Z\) is
the fundamental cycle of a translate of \(T_P\).
\end{lemma}

\begin{proof}
For \(v\in P\) let \(\tau_v(x)=x+v\). Apply the product boundary
identity in \cite[\S2.6, p.~316]{DP} to \(i_\#Z\) in Euclidean
space. Since \(\partial Z=0\), the boundary of \([0,1]\times i_\#Z\)
consists of its two ends. As above, the identity holds in the
closed subset \([0,1]\times i(T)\). Push it forward by the Lipschitz
map \(F(s,z)=i^{-1}(z)+sv\) to get
\[
      (\tau_v)_\# Z-Z=\partial F_\#([0,1]\times i_\#Z).
\]
On the cylinder the tangential rank of \(F\) is at most two almost
everywhere. The area formula makes the swept three-chain zero, so
\(Z\) and \(\mu\) are invariant under translation by \(v\).

Write \(\mu=\HH^2\llcorner S\) for a Borel carrier \(S\).
Integrating \(\mu(T\setminus(S-y))=0\) over \(y\in T_P\) and applying
Fubini shows that for \(\mu\)-almost every \(x\) the coset \(x+T_P\)
lies in \(S\) up to a set of area zero. One such coset exhausts
\(\mu\), since its area is \(A\). The only nonzero coefficient is one.
\end{proof}

\section{Classes of rank four}\label{sec:rankfour}

For a positive definite form \(G\) on a Euclidean space, write
\(G[h]=G(h,h)\) and \(\Delta_2(\Gamma,G)\) for the least area of a
rank-two sublattice of \(\Gamma\) measured in \(G\). We use Rankin's
theorem in dimension four \cite[Theorem~5]{Rankin}, in the normalization
\begin{equation}\label{eq:rankin}
           \Delta_2(\Gamma,G)^2\le \tfrac32\covol_G\Gamma.
\end{equation}
Equality characterizes, up to similarity in the given metric, the
lattice
\[
            D_4=\{m\in\Z^4:\textstyle\sum_i m_i\in 2\Z\}.
\]

To apply this inequality to the dual lattice, we first recover an
area bound from three lengths. Set
\[
    F(x,y,z)=xy-\tfrac14(x+y-z)^2 .
\]
This is a symmetric function of the three squared side lengths of a
triangle, equal to four times its squared area. On the convex cone
\[
          x,y,z\ge0,\qquad x\le y+z,\quad y\le z+x,\quad z\le x+y,
\]
the function is monotone under coordinatewise comparison.
All partial derivatives are nonnegative there, since
\({\partial_x F=(y+z-x)/2}\) and \(F\) is symmetric.
Integrate along the segment between the two triples.

\begin{lemma}\label{lem:three}
Let \(\alpha,\beta,\gamma\) be the three nonzero elements of a
two-dimensional subspace of \(L\). The triple
\((x,y,z)=(\ell(\alpha)^2,\ell(\beta)^2,\ell(\gamma)^2)\) belongs
to the preceding cone and satisfies
\[
                         F(x,y,z)\ge\Delta^2.
\]
\end{lemma}

\begin{proof}
Choose shortest representatives \(a,b,c\), respectively. Since
\(a+b\) and \(a-b\) both represent \(\gamma\),
\(z\le\min\{|a+b|^2,|a-b|^2\}\le x+y\). This also proves the other
two inequalities. Relabel so that \(x\le y\le z\).

If \(b+c\) or \(b-c\) is parallel to \(a\), it equals \(ma\) for
an odd integer \(m\). Indeed, \(a\) is primitive. If
\(a=la'\) for \(a'\in\Lambda\) and an integer \(|l|>1\), then
\(l\) is odd and \(a'\) is a shorter
representative of \(\alpha\). Comparing
\(b,c\) with \(b\pm2a,c\pm2a\), respectively, gives
\(|\langle a,b\rangle|,|\langle a,c\rangle|\le x\). Thus \(|m|\le2\),
so \(|m|=1\). The periods \(a,b\) are independent by their parities.
Now \(c=\pm a\pm b\) and \(F(x,y,z)=|a\wedge b|^2\ge\Delta^2\).

Otherwise both \((a+b+c)/2\) and \((a+b-c)/2\) are lattice vectors
independent of \(a\). Applying the parallelogram identity after
wedging with \(a\), we get
\[
    4\Delta^2\le |a\wedge b|^2+|a\wedge c|^2
             \le x(y+z)\le 3xy\le 4F(x,y,z).
\]
Here we used \(z\le 2y\) and \(0\le x+y-z\le x\le y\).
\end{proof}

A rank-two lattice admits a basis \(h,k\) with
\({0\le2G(h,k)\le G[h]\le G[k]}\). Take \(h\) shortest,
complete it to a basis, and reduce the second vector along \(h\),
changing sign if necessary. We use this reduction twice.

Call a positive semidefinite form \(B\) on the dual space
\emph{admissible for \(w\)} if
\begin{equation}\label{eq:admissible}
          B[h]\ge\ell(C_w\bar h)^2\qquad(h\in\Lambda^*).
\end{equation}
By Lemma~\ref{lem:slice}, \(A^2Q\) is admissible. We separate the
determinant estimate, which holds for every admissible form, from
the strict inequality for actual cycles.

\begin{proposition}\label{prop:full}
If \(C_w\) has rank four, every admissible \(B\) satisfies
\begin{equation}\label{eq:det}
             \Delta^2\le\frac{3}{2V}\sqrt{\det B}.
\end{equation}
Every rectifiable cycle of class \(w\) and mass \(A\) satisfies
\[
              A^4>\tfrac83 V\Delta^2\ge\tfrac{16}9\Delta^4.
\]
\end{proposition}

\begin{proof}
For \(\epsilon>0\) put \(G=B+\epsilon I\). Choose a reduced basis
\(h,k\) of a least-area plane lattice in \((\Lambda^*,G)\). This
lattice is saturated, so \(\bar h,\bar k\) are independent. The
images of \(h,k,h-k\) under reduction followed by \(C_w\) are
the three nonzero elements of a two-dimensional subspace of \(L\).
Let \(x,y,z\) be the squared lengths of their shortest lifts.

Reduction puts the triple \(G[h],G[k],G[h-k]\) in the cone above.
By \eqref{eq:admissible} it dominates \(x,y,z\) coordinatewise.
Lemma~\ref{lem:three} and the monotonicity of \(F\) give
\begin{align*}
 \Delta^2 &\le F(x,y,z)
 \le F\bigl(G[h],G[k],G[h-k]\bigr)\\
 &=\Delta_2(\Lambda^*,G)^2\le \frac3{2V}\sqrt{\det G}.
\end{align*}
The last step is \eqref{eq:rankin}, since
\(\covol_G\Lambda^*=\sqrt{\det G}/V\).
Letting \(\epsilon\downarrow0\) proves \eqref{eq:det}.

For \(B=A^2Q\) the trace condition \(\tr Q=2\) gives
\(\sqrt{\det B}\le A^4/4\) by the arithmetic--geometric mean
inequality. Hence \({A^4\ge8V\Delta^2/3}\). Also
\({V\ge2\Delta^2/3}\) by \eqref{eq:rankin} for \(\Lambda\).

If \(A^4=8V\Delta^2/3\), then \(Q=I/2\) and equality holds in
\eqref{eq:det}. For \(0\ne h\in\Lambda^*\) set
\[
                  r_h=\ell(C_w\bar h)^2/B[h]\le1 .
\]
Since \(L\) is finite and \(B\) is positive definite, \(r_h\to0\)
as \(|h|\to\infty\). Only finitely many \(h\) have \(r_h=1\).
For each of them, equality in Cauchy--Schwarz in \eqref{eq:slice}
implies \(|\Pi_x h|^2=Q[h]\) almost everywhere. Fix an \(x\)
where all these identities hold and put
\[
       B_t=A^2\bigl((1-t)Q+t\Pi_x\bigr).
\]
For small \(t>0\) this form is still admissible. Indeed it agrees
with \(B\) on the covectors with \(r_h=1\), while \(B_t\ge(1-t)B\)
and \(\sup_{r_h<1} r_h<1\). Since \(\Pi_x\) has eigenvalues
\(1,1,0,0\), we obtain
\[
          \sqrt{\det B_t}=\frac{A^4}{4}(1-t^2)<\sqrt{\det B}.
\]
This contradicts \eqref{eq:det}.
\end{proof}

\section{Lifting a class of rank two}\label{sec:lift}

Suppose \(C_w\) has rank two. Write
\(W=\im C_w\subset L\). Every basis of \(W\) has exterior product
\(w\), since the only nonzero scalar in \(\F\) is one.

\subsection{A plane and its normal lattice}\label{sec:plane}
Choose \(u\) shortest among all periods whose reduction lies in
\(W\setminus\{0\}\). Next choose \(v\) to minimize \(|u\wedge v|\)
subject to \(\bar v\in W\setminus\langle\bar u\rangle\).
Discreteness of \(\bigwedge^2\Lambda\) gives the second minimum.
For \(P=\operatorname{span}_{\R}\{u,v\}\) we claim
\[
            \Lambda\cap P=\Z u+\Z v,\qquad [T_P]=w .
\]
Indeed, \(u\) is primitive by the choice of its length. Complete
it to a basis \(u,v_0\) of \(\Lambda\cap P\) and write
\(v=j u+k v_0\). Independence modulo two forces \(k\) to be odd.
Thus \(\bar v_0\) is admissible in the choice of \(v\), so \(|k|=1\).

Rescale lengths so that \(|u|=1\). Both \(A\) and \(\Delta\) now
use the rescaled metric, as do the lengths of periods and the
identification of covectors with vectors. Reduce \(v\) along \(u\), and
choose its sign so that
\[
 s=\langle u,v\rangle\in[0,1/2],\qquad b=|v|^2\ge1 .
\]
We still have \(\bar v\in W\setminus\langle\bar u\rangle\), and
\(b\ge1\) by minimality of \(u\). For the rest of
the rank-two argument put
\[
 d=\Delta^2,\qquad H=|u\wedge v|^2=b-s^2,\qquad R=\max\{1,H\}.
\]
In particular \(d\le H\) and \(1\le R\le b\le R+1/4\). We do not
yet know whether \(T_P\) has least area in \(w\).

Write \(N=P^\perp\) and \(\Gamma=\Pi_N\Lambda\), a lattice in \(N\)
since \(u,v\) extend to a basis of \(\Lambda\). Set
\(c=\min_{0\ne g\in\Gamma}|g|^2\). For any \(g\ne0\) in \(\Gamma\)
choose a lift
\[
         n_g=a u+r v+g\in\Lambda,\qquad
         p=|a|\le\tfrac12,\quad q=|r|\le\tfrac12 .
\]
Since \(u,v\) generate \(\Lambda\cap P\), such a lift exists and
\(p,q\) depend only on \(g\). Comparison with
\(u\wedge n_g\) and \(v\wedge n_g\) gives
\begin{equation}\label{eq:proj}
        d\le |g|^2+Hq^2,\qquad d\le b|g|^2+Hp^2 .
\end{equation}
The periods \(v\pm2n_g\) have the parity of \(v\).
By minimality of \(|u\wedge v|\),
\[
    H\le H(1-2q)^2+4|g|^2,\qquad |g|^2\ge Hq(1-q).
\]
By \eqref{eq:proj},
\((1-q)d\le(1-q)|g|^2+Hq^2(1-q)\le |g|^2\).
Together with \(q^2\le1/4\) in \eqref{eq:proj} this gives
\begin{equation}\label{eq:normal}
       |g|^2\ge (1-q)d,\qquad
       4c\ge\max\{2d,4d-H\}.
\end{equation}

\subsection{Three squared lengths}
Let \(e,f\in P\) be the basis dual to \(u,v\) in \(P\). We will
apply \eqref{eq:slice} to integral extensions of
\[
          \eta_1=e,\qquad \eta_2=f,\qquad
          \eta_+=e+f,\qquad \eta_-=e-f.
\]
For any such extension \(h\) of \(\eta_i\), the contraction
\(C_w\bar h\) depends only on \(i\), since \(w=\bar u\wedge\bar v\).
Set \(D_i=\ell(C_w\bar h)^2\). Then
\begin{equation}\label{eq:parities}
 (D_1,D_2,D_+,D_-)=(D,1,E,E),\quad D=\ell(\bar v)^2,\quad
                  E=\ell(\bar u+\bar v)^2 .
\end{equation}
Both \(D\) and \(E\) are at least \(R\).
In fact, every period \(v'\) in either of the two parities defining
\(D,E\) has \(|v'|\ge1\) and \(|u\wedge v'|^2\ge H\).

Within \(P\) the squared minima in the same order are
\(b,1,1+b-2s,1+b-2s\). This follows by taking the parities of
\(i,j\) in the identity
\[
 |iu+jv|^2=(1-s)i^2+(b-s)j^2+s(i+j)^2.
\]
If \(v'\notin P\) and \(\bar v'\in W\), then
\(v'\in\Z u+\Z v+2\Lambda\), so \(\Pi_Nv'\in2\Gamma\setminus\{0\}\).
Consequently
\begin{equation}\label{eq:outside}
      D\ge\min\{b,4c\},\qquad E\ge\min\{1+b-2s,4c\}.
\end{equation}

\subsection{Averaging integral extensions}
For a covector \(\eta\in P\) integral on \(\Lambda\cap P\), the
extensions to \(\Lambda^*\) are precisely the vectors
\(\eta+\xi\) with \(\xi\) in one coset of \(\Gamma^*\) in \(N\).
Saturation gives an extension, and the differences of extensions
form the lattice \(\Lambda^*\cap N=\Gamma^*\).
For \(0\ne g\in\Gamma\) integrality on \(n_g\) gives
\begin{equation}\label{eq:residue}
           \langle \xi,g\rangle\equiv-\langle\eta,n_g\rangle
                                    \pmod{\Z}.
\end{equation}
We choose a probability distribution on this coset with mean zero.
This removes the mixed terms of \(Q\). The useful feature in
dimension two is that three linear functions of \(\xi\) can be
controlled by the same rounding rule.

Put \(\psi(t)=\{t\}(1-\{t\})\), where \(\{t\}\) is the fractional
part. This is an even, one-periodic function bounded by \(1/4\).
For \(t\in[0,1]\), rounding \(t\) to one with probability \(t\)
and to zero otherwise gives mean error zero and mean squared error
\(\psi(t)\). We will couple two such roundings so that their sum
rounds the sum of the coordinates to an adjacent integer.

Put
\[
         \sigma=\tr(Q\Pi_P),\qquad \tau=\tr(Q\Pi_N),
         \qquad \sigma+\tau=2.
\]

Thus \(2\tau\) is the mean squared deviation in
\eqref{eq:tilt}, since
\begin{equation}\label{eq:geometry}
       \|\Pi_x-\Pi_P\|_{\HS}^2=2\tr(\Pi_x\Pi_N).
\end{equation}

\begin{lemma}\label{lem:round}
Let \(\lambda_i\ge0\) for \(i=1,2,+,-\). Suppose that
\begin{equation}\label{eq:bounds}
 \sum_i\lambda_i\eta_i\otimes\eta_i\le K_P\Pi_P,\qquad
 \sum_i\lambda_i\psi(\langle\eta_i,n_g\rangle)\le K_N|g|^2
 \quad(0\ne g\in\Gamma).
\end{equation}
Then
\begin{equation}\label{eq:round}
             \sum_i\lambda_iD_i\le A^2(K_P\sigma+K_N\tau).
\end{equation}
\end{lemma}

\begin{proof}
Let \(G=Q|_N+\epsilon I_N\) as a quadratic form, with \(\epsilon>0\).
Take a reduced basis \(h_1,h_2\) of \(\Gamma^*\) for \(G\), as in
Section~\ref{sec:rankfour}. Let \(g_1,g_2\) be the Euclidean dual
basis in \(\Gamma\) and put \(g_3=g_1+g_2\). With
\(a_0=G(h_1,h_2)\) define
\[
      (\beta_1,\beta_2,\beta_3)
         =(G[h_1]-a_0,G[h_2]-a_0,a_0).
\]
Reduction makes all three coefficients nonnegative. Expanding in
the basis \(h_1,h_2\) and taking the Euclidean trace gives
\begin{equation}\label{eq:gauss}
 G[\xi]=\sum_{j=1}^3\beta_j\langle g_j,\xi\rangle^2,\qquad
 \sum_{j=1}^3\beta_j|g_j|^2=\tr G=\tau+2\epsilon.
\end{equation}

For a fixed \(i\), let \(x,y\in[0,1)\) be the fractional coordinates
of its extension coset in the basis \(h_1,h_2\). With \(U\) uniform
on \([0,1]\), choose
\[
    \xi_i=(x-\mathbf1_{\{U<x\}})h_1
          +(y-\mathbf1_{\{U>1-y\}})h_2 .
\]
This vector belongs to the desired coset and has mean zero.
The indicator intervals are disjoint if \(x+y\le1\) and cover the
unit interval up to endpoints if \(x+y\ge1\). Thus the sum of the
indicators takes only the floor and ceiling of \(x+y\) almost surely.
The two coordinates and their sum have second moments
\(\psi(x),\psi(y),\psi(x+y)\), respectively. By \eqref{eq:residue},
\[
       \E\langle g_j,\xi_i\rangle^2
                =\psi(\langle\eta_i,n_{g_j}\rangle),\qquad 1\le j\le3.
\]
Apply \eqref{eq:admissible} with \(B=A^2Q\) to
\(h=\eta_i+\xi_i\) and average.
The cross term vanishes, so
\[
   D_i/A^2\le Q[\eta_i]+\E G[\xi_i].
\]
We use \eqref{eq:gauss} for all \(i\) with the same \(\beta_j,g_j\).
Weighting by \(\lambda_i\) and summing gives
\begin{align*}
 \frac{1}{A^2}\sum_i\lambda_iD_i
 &\le\tr\Bigl(Q\sum_i\lambda_i\eta_i\otimes\eta_i\Bigr)
     +\sum_j\beta_j\sum_i\lambda_i\psi(\langle\eta_i,n_{g_j}\rangle)\\
 &\le K_P\sigma+K_N(\tau+2\epsilon),
\end{align*}
by \eqref{eq:bounds}. Let \(\epsilon\downarrow0\).
\end{proof}

\section{The minimum and its equality cases}\label{sec:minimum}

We apply Lemma~\ref{lem:round} twice. The first choice of weights
bounds \(H\), the squared area of \(T_P\), even if a shortest period
lies outside \(P\). When \(A\le\Delta\), this bound and
\eqref{eq:outside} show that \(D,E\) both attain their planar
values. The second choice then yields \(A^2\ge H\) and forces
\(\tau=0\) at the minimum.

\subsection{Four test covectors}
The covectors \(e+f\) and \(e-f\) give the same squared minimum \(E\).
We choose their weights to sum to one and differ by \(2s\), matching
the off-diagonal entry of twice the metric on \(P\). Set
\[
    (\lambda_1,\lambda_2,\lambda_+,\lambda_-)
       =(1,R,\tfrac12+s,\tfrac12-s),\qquad S=D+R+E .
\]
By \eqref{eq:parities}, \(\sum_i\lambda_iD_i=S\ge3R\).
Since \(R\le b\) and \(b\ge1\), the tangential comparison
in \eqref{eq:bounds} holds with \(K_P=2\). Indeed, in the basis
\(u,v\) it reads
\[
    \begin{pmatrix} 2&2s\\2s&R+1\end{pmatrix}
       \le 2\begin{pmatrix}1&s\\s&b\end{pmatrix}.
\]

For \(g\ne0\) put
\[
 W_g=\sum_i\lambda_i\psi(\langle\eta_i,n_g\rangle),\qquad
 U=\psi(p)+\psi(q)+\psi(p+q),
\]
with \(p,q\) as in Section~\ref{sec:plane}. Since \(\psi\) is even,
the last two terms before weighting are \(\psi(p+q),\psi(p-q)\)
in some order. Their weights sum to one and
\[
    \psi(p+q)-\psi(p-q)=2\min\{p,q\}(1-2\max\{p,q\})\ge0.
\]
Writing \(m=p+q\) and using \(p^2+q^2\ge m^2/2\) gives
\begin{equation}\label{eq:variance}
 \begin{split}
 W_g &\le (R-1)/4+U,\\
 U &=2m-m^2-p^2-q^2\le2m-\tfrac32m^2\le\tfrac23 .
 \end{split}
\end{equation}
Define
\[
            C=\sup_{0\ne g\in\Gamma}\frac{d\,W_g}{|g|^2}.
\]
Equations \eqref{eq:normal} and \eqref{eq:variance} give
\(C\le(R-1)/2+4/3\le4R/3\). Applying \eqref{eq:round}
with \(K_P=2\) and \(K_N=C/d\) gives
\begin{equation}\label{eq:four}
        3R\le S\le A^2\left(2\sigma+\frac{C}{d}\tau\right).
\end{equation}

\subsection{Three test covectors}
Set
\[
        M=1+b-s,\qquad k=\frac{M}{4c}.
\]
Notice that \(M\le2H\), since \(2H-M=b-1+s(1-2s)\ge0\).
With weights \((1-s,b-s,s,0)\) the tangential form is exactly the
identity on \(P\), by the formula for \(|iu+jv|^2\) used above.
The sum of the weights is \(M\), so \(\psi\le1/4\) gives
\(K_N=k\) in \eqref{eq:bounds}. Whenever the three length minima are
attained in \(P\), we obtain
\begin{equation}\label{eq:three}
 2H=(1-s)b+(b-s)+s(1+b-2s)
       \le A^2\bigl(2-(1-k)\tau\bigr).
\end{equation}
In particular, \eqref{eq:three} holds if \(4c\ge M\), by
\eqref{eq:outside} and \(M\ge1+b-2s\ge b\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Flat subtori give the upper bound. Suppose \(A\le\Delta\).
Proposition~\ref{prop:full} excludes rank four. In rank two,
\eqref{eq:four}, \(C\le4R/3\) and \(\sigma+\tau=2\) yield
\[
          3R\le\max\{4d,8R/3\}.
\]
Consequently \(H\le R\le4d/3\), whence
\[
                4c\ge4d-H\ge2H\ge M.
\]
Thus \eqref{eq:three} gives \(d\le H\le A^2\le d\). We now have
\(4c\ge3H\) and \(k\le2/3\), so equality in \eqref{eq:three}
forces \(\tau=0\). It follows from \eqref{eq:geometry} that
\(\Pi_x=\Pi_P\) almost everywhere.
Lemma~\ref{lem:rigid} applies since \(A=\sqrt H\).
\end{proof}

\section{Classes near the minimum}\label{sec:near}

At \(A^2=4d/3\), the estimate \(C\le4R/3\) no longer excludes
\(\sigma=0\) in \eqref{eq:four}. The next lemma makes the coefficient
of \(\tau\) strictly smaller than \(S/2\) throughout the range
\(A^2\le4d/3\). This will allow division by \(\sigma\) and will
force \(\tau=0\) at equality in the resulting bound for \(S\).

\begin{lemma}\label{lem:sharper}
With the notation of Section~\ref{sec:minimum}, \(C<3S/8\).
\end{lemma}

\begin{proof}
First,
\begin{equation}\label{eq:alt}
                      D\ge\min\{b,4d/b\}.
\end{equation}
Indeed, if \(D<b\), a shortest representative \(v'\) of \(\bar v\)
lies outside \(P\). The periods \(v,(v'-v)/2\) are independent,
so \(bD\ge |v\wedge v'|^2\ge4d\).

Fix \(0\ne g\in\Gamma\) and put \(z=d/|g|^2\).
By \eqref{eq:normal}, \(z\le2\) and \(z(1-q)\le1\).
We also have \(z(1-p)\le b\). For \(p\ge q\) this follows from
\(b\ge1\). For \(p<q\), use
\(Hp(1-p)\le Hq(1-q)\le |g|^2\) in \eqref{eq:proj} to get
\(z(1-p)\le b(1-p)+p\le b\).

To estimate \eqref{eq:variance}, put
\[
      \alpha=\max_{0\le m\le1}\frac{2m-3m^2/2}{2-m}.
\]
We have \({1/2\le\alpha<13/24}\). The lower bound follows at \(m=1\).
For the upper bound, the quadratic \(36m^2-61m+26\) is positive
since its discriminant is negative. As \(z(2-m)\le1+b\), we have
\(zU\le\alpha(1+b)\).
For the other bound, complete the square in \(p\) to obtain
\[
      U=\tfrac12(1-q)(1+3q)-2\bigl(p-(1-q)/2\bigr)^2 .
\]
Since \(zq(1-q)\le d/H\) and \(H\ge3b/4\), it follows that
\[
          zU\le\tfrac12(1+3d/H)\le\tfrac12(1+4d/b).
\]
Together with \eqref{eq:alt} these estimates give
\(zU\le\alpha(1+D)\). By \eqref{eq:variance} and \(z\le2\),
\[
 C\le\frac{R-1}{2}+\alpha(1+D)
   <\frac{R-1}{2}+\frac{13(1+D)}{24}
   \le\frac38(D+2R)\le\frac38S .
\]
The penultimate inequality is \(1+4D\le6R\), since
\(D\le b\le R+1/4\) and \(R\ge1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
By Proposition~\ref{prop:full} the class \(w\) has rank two.
Choose \(u,v\) as in Section~\ref{sec:plane}, resolving any ties
once for the whole class \(w\). Let \(Z\) be any representative
with \(A^2\le4d/3\).
By \eqref{eq:four} and Lemma~\ref{lem:sharper},
\[
 \left(\tfrac12S-\tfrac83d\right)\sigma
    \le -\left(\tfrac12S-\tfrac43 C\right)\tau ,
\]
using \(\sigma+\tau=2\). The right side is strictly negative
if \(\tau>0\). Thus \(\sigma=0\) is impossible, and division gives
\begin{equation}\label{eq:S}
           3H\le S\le\tfrac{16}3d ,
       \qquad S=\tfrac{16}3d\ \Longrightarrow\ \tau=0 .
\end{equation}

Both \(D\) and \(E\) attain their planar values. Otherwise the
improved minimum is at least \(4c\) by \eqref{eq:outside}, and
the other two terms of \(S\) are at least \(H\) each. This gives
\({S\ge4c+2H\ge4d+H}\), so \(H\le4d/3\) by \eqref{eq:S}.
Then \({4c\ge4d-H\ge2H\ge M}\), ruling out either
strict improvement. Thus \eqref{eq:three} applies and
\(S=2M+R-1\ge2M\).

Put \(r_0=H/d\) and \(\rho=A^2/d\). By \eqref{eq:S},
\[
  1\le r_0\le\tfrac{16}9,\qquad
  k=\frac{M}{4c}\le \frac{8}{3(4-r_0)} .
\]
By \eqref{eq:three}, \(r_0\le\rho\max\{1,k\}\).
Suppose \(r_0>4/3\). Since \(r_0\le16/9<2\), we have
\({r_0(4-r_0)>32/9}\) and hence \(k<3r_0/4\). Then
\(\rho\max\{1,k\}<r_0\), a contradiction. Using \(M\le2H\),
\eqref{eq:normal} and \eqref{eq:three}, we conclude that
\begin{equation}\label{eq:closeness}
  r_0\le4/3,\qquad
  k\le\frac{2H}{4d-H}=\frac{2r_0}{4-r_0}\le1,\qquad
  H\le A^2 .
\end{equation}
If \(k=1\), the coefficient of \(\tau\) in \eqref{eq:three}
vanishes. Then \(r_0=4/3\) and \({M=4c\ge8d/3}\), so
\({16d/3\ge S\ge2M\ge16d/3}\). Thus \eqref{eq:S} gives
\(\tau=0\). Example~\ref{ex:Dfour}
shows that \(k=1\) can occur.

Since \(T_P\) represents \(w\) and has area \(\sqrt H\le A\),
it minimizes in \(w\). Indeed, the bound applies to every competitor
of mass at most \(2\Delta/\sqrt3\), and larger masses exceed \(\sqrt H\).
At mass \(\sqrt H\), either \(k<1\) and \eqref{eq:three} forces
\(\tau=0\), or \(k=1\) and we have just proved the same conclusion.
Lemma~\ref{lem:rigid} shows that all minimizers are translates of
\(T_P\). Their common tangent plane determines \(P\) uniquely.

Finally, by \eqref{eq:geometry} the left side of \eqref{eq:tilt}
equals \(2\tau\). If \(r_0=4/3\),
then \(A^2=H\), so \(Z\) is a minimizer and \(\tau=0\).
Otherwise \eqref{eq:three}
and \eqref{eq:closeness} give
\[
 2\tau\le 4\frac{4-r_0}{4-3r_0}\left(1-\frac{r_0}{\rho}\right)
       \le 12\left(1-\frac1{\rho}\right).
\]
Indeed, \({(r_0-1)(4-3\rho)\ge0}\) gives
\(\rho-r_0\le(4-3r_0)(\rho-1)\), and \(4-r_0\le3\).
\end{proof}

\section{Consequences}\label{sec:consequences}

\subsection{The sharp systolic ratio}
Theorem~\ref{thm:main} identifies the squared systolic ratio of a
flat four-torus with the rank-two Rankin invariant \(\Delta^2/V\).
For the local maxima of this lattice invariant, see Mehra
\cite[Theorem~1.1]{Mehra}. The global upper bound \eqref{eq:rankin}
extends to every conformal class containing a flat metric. The proof
uses averaging over translations, as in Hebda's work on a rank-six
stable systolic invariant \cite[Theorem~6.7]{Hebda}.

\begin{corollary}\label{cor:ratio}
Let \(g_0\) be the flat metric on \(T=\R^4/\Lambda\), and let
\(g=f^2g_0\) for a smooth positive function \(f\).
With \(\E_0\) denoting the average for \(g_0\)-volume,
\[
  \frac{\sys_2(T,g;\F)^2}{\vol_g(T)}
     \le \frac{\Delta_2(\Lambda)^2}{V}
          \frac{(\E_0 f^2)^2}{\E_0 f^4}
     \le \frac{\Delta_2(\Lambda)^2}{V}
     \le \frac32 .
\]
The maximum in this conformal class occurs exactly at constant
rescalings of \(g_0\). The value \(3/2\) is attained precisely when
\(f\) is constant and \(\Lambda\) is similar to \(D_4\).
\end{corollary}

\begin{proof}
Average the \(g\)-areas of the translates of a \(g_0\)-shortest
subtorus over \(T\). Each translate is essential, and the average
equals \(\Delta\,\E_0 f^2\) by Fubini. The volume is \(V\E_0 f^4\).
Cauchy--Schwarz gives the second inequality, strictly for nonconstant
\(f\). The equality statements follow from Theorem~\ref{thm:main}
and Rankin's theorem.
\end{proof}

\subsection{Unit cubical cycles}
Let \(\Lambda\subseteq\Z^4\) have full rank. Let \(c_2(\Lambda)\)
be the least number of squares in a cellular two-cycle of nonzero
class over \(\F\) in the quotient of the unit cubulation by
\(\Lambda\).

\begin{corollary}\label{cor:cubes}
We have \(c_2(\Lambda)\ge\Delta_2(\Lambda)\), with equality if and
only if a coordinate two-plane \(P\) satisfies
\(\covol(\Lambda\cap P)=\Delta_2(\Lambda)\). All cycles attaining
this bound are the square tilings of the corresponding translates
of \(T_P\) through grid vertices.
\end{corollary}

\begin{proof}
Open squares in the quotient are embedded and have disjoint
interiors. Triangulating upstairs compatibly with translations gives
a rectifiable cycle of the same class whose mass is the number of
squares, even when some boundary faces are identified. The lower
bound follows from Theorem~\ref{thm:main}. At equality the cycle is
a translated subtorus. The interior of a single participating square
determines its coordinate tangent plane, and the closure gives a
grid vertex on the translate. Conversely, every indicated translate
is tiled by unit squares and is homologically nonzero.
\end{proof}

As in \cite[\S1.1]{Ng}, translation by \((1/2,1/2,1/2,1/2)\)
gives the dual cubulation.
Pair each cell with the complementary dual cell having the same
center. This reverses incidences upstairs and commutes with lattice
translations, so the incidence multiplicities also agree in the
quotient. Cellular duality thus sends a two-cocycle to a dual
two-cycle of the same weight and identifies coboundaries with
boundaries. Hence the \(X\)- and \(Z\)-distances in Hastings's
four-dimensional toric code \cite[Conjecture~1]{Hastings} both
equal \(c_2(\Lambda)\).
The lattice \(\Z^4\) gives equality with \(\Delta_2\).

\begin{example}\label{ex:Dfour}
The lattice \(D_4\) illustrates both the difference between the two
minima and the endpoint in Theorem~\ref{thm:near}. Each period has
even squared length. The Gram determinant of two independent periods
is \(0\) or \(3\) modulo four and hence at least three. The periods
\(e_1+e_2\) and \(e_1+e_3\) attain three. Every coordinate plane
meets \(D_4\) in an index-two sublattice of the square grid.
The geometric bound and integrality of the square count give
\[
       \sys_2(\R^4/D_4;\F)=\sqrt3,\qquad c_2(D_4)=2 .
\]
The cubical value also appears in \cite[Table~III]{AHHW}.

Each coordinate torus has area \(2=2\Delta/\sqrt3\).
By symmetry it suffices to consider the plane
\({P_{12}=\operatorname{span}_{\R}\{e_1,e_2\}}\).
The periods \(u=e_1+e_2,\ v=e_1-e_2\) form a basis of
\(D_4\cap P_{12}\). Hence \([T_{P_{12}}]=w=\bar u\wedge\bar v\).
Note that \(u-v=2e_2\notin 2D_4\). The inner product modulo two
vanishes on \(W=\im C_w=\langle\bar u,\bar v\rangle\).
An independent pair reducing into \(W\) has even Gram entries,
so its squared area is a positive multiple of four. This applies
to any basis of a subtorus representing \(w\). The minimizing
subtorus of Theorem~\ref{thm:near} thus has area at least two.
Hence the coordinate torus minimizes and its translates are
all the minimizers.

This example realizes \(k=1\) in \eqref{eq:three}. Indeed, \(u\) is a
shortest period and the same divisibility shows that \(v\) minimizes
\(|u\wedge v|\) in Section~\ref{sec:plane}. After scaling by
\(1/\sqrt2\), we have \(b=H=1\), \(s=0\), \(d=3/4\) and \(c=1/2\),
since the projected lattice before scaling is \(\Z^2\). Hence
\(M=4c=2\).
\end{example}

\subsection{A sharp trace bound}\label{sec:trace}
Even when a shortest period is chosen independently for each
covector, \eqref{eq:admissible} determines the minimum and
the minimizing planes.

\begin{corollary}\label{cor:trace}
Let \(w\ne0\), and let \(B\) be admissible for \(w\). Then
\[
                   \tfrac12\tr B\ge\Delta^2.
\]
Equality holds precisely when \(w=[T_P]\) and \(B=\Delta^2\Pi_P\)
for a rational two-plane \(P\) with \(\vol_2(T_P)=\Delta\).
If \(C_w\) has rank four, then \(\tfrac12\tr B\ge4\Delta^2/3\),
and the constant \(4/3\) is sharp for admissible forms.
\end{corollary}

\begin{proof}
Since \(w\ne0\) forces \(B\ne0\), set \(A^2=\tfrac12\tr B\)
and \(Q=B/A^2\). In rank four,
\eqref{eq:det} and \(\sqrt{\det B}\le A^4/4\) give
\(A^4\ge8V\Delta^2/3\ge16\Delta^4/9\).

Suppose \(A\le\Delta\). Then \(C_w\) has rank two. Use the
normalization in Section~\ref{sec:plane}. Under
\(\Lambda\mapsto t\Lambda\), the dual vectors transform by
\(h\mapsto h/t\) and we replace \(B\) by \(t^4B\), preserving
admissibility and \(Q\). The proof of Theorem~\ref{thm:main} through
\(\tau=0\) uses only \eqref{eq:admissible}, \(Q\ge0\) and
\(\tr Q=2\). Thus \(A^2=d=H\), and \(Q\) vanishes on \(N\) by
positive semidefiniteness. Apply \eqref{eq:admissible} to integral
extensions of the four covectors to obtain
\[
        d Q[e]\ge b,\qquad d Q[f]\ge1,\qquad
        d Q[e\pm f]\ge1+b-2s.
\]
The weights of \eqref{eq:three} give equality in their sum.
Thus \(d Q[e]=b\), \(d Q[f]=1\) and, if \(s>0\), the plus sign
gives \(d\langle Qe,f\rangle=-s\). When \(s=0\), the two signs
force this mixed entry to be zero. Since \(d=b-s^2\), these are the
entries of the Euclidean metric times \(d\) in the dual basis \(e,f\).
Hence \(Q=\Pi_P\). Conversely, for a subtorus of area \(\Delta\)
the admissibility of \(\Delta^2\Pi_P\) follows from
Lemma~\ref{lem:slice}.

For sharpness take \(D_4\), with \(\Delta^2=3\)
(Example~\ref{ex:Dfour}), and the following skew-symmetric
similarity \(J\colon D_4^*\to D_4\) (see \cite[\S7.1, p.~19]{Berge}).
Set
\[
 U=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 J=\begin{pmatrix}0&U\\-U&0\end{pmatrix}.
\]
Then \(J^t=-J\) and \(J^tJ=2I\).
The columns of \(J\) lie in \(D_4\), as does the image
\((1,0,-1,0)^t\) of \((1,1,1,1)^t/2\). Thus
\(J D_4^*\subseteq D_4\), since
\(D_4^*=\Z^4+\Z(1,1,1,1)^t/2\). The image has covolume
\(|\det J|/2=2\), so the inclusion is equality.

Reducing this lattice isomorphism gives an isomorphism
\(\bar J\colon D_4^*/2D_4^*\to D_4/2D_4\).
The integral pairing \((h,k)\mapsto k(Jh)\) is alternating.
Its reduction therefore defines a class \(w\) with
\(C_w=\bar J\). For every \(h\in D_4^*\) we have
\[
             \ell(C_w\bar h)^2\le |Jh|^2=2|h|^2.
\]
Thus \(B=2I\) is admissible and
\(\tfrac12\tr B=4=4\Delta^2/3\).
\end{proof}

Even the level-set constraint \(h(Jh)=0\) holds here.
Strictness for cycles in Proposition~\ref{prop:full} uses the
equality condition in Cauchy--Schwarz.

\end{document}